\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\aidisclosure}{The author used agentic AI tools developed by OpenAI and Anthropic to carry out their research strategy and assist with Lean formalisation and manuscript preparation. The author takes full responsibility for the content.}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\usepackage{hyperref}
\title[Finite intervals between countable Hausdorff topologies]{Every Finite Distributive Lattice Is an Interval Between Hausdorff Topologies on a Countable Set}
\author{Aran S. Ziegler}
\thanks{Version 1, 31 December 2026. ORCID: \href{https://orcid.org/0009-0004-8313-9696}{0009-0004-8313-9696}. CC BY 4.0. DOI: \href{https://doi.org/10.5281/zenodo.25830219}{\nolinkurl{10.5281/zenodo.25830219}}.}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{aran@ziegler.co.nz}
\subjclass[2020]{54A10, 06D05, 54D10}
\keywords{Lattice of topologies, Hausdorff topologies, finite distributive lattices, ultrafilters, Lean 4}
\begin{document}
\begin{abstract}
Good, McIntyre and Watson asked which finite lattices are isomorphic to full intervals between Hausdorff topologies on a countable set, and conjectured that the five-element lattice of downsets of a three-element poset with two incomparable minima and one maximum cannot occur. We show that every finite nonempty distributive lattice is realised by such an interval on a countably infinite set, in ZFC. The construction uses a free ultrafilter and finite iterated ultrafilters on tuples of distinct depths to encode the order relation. It gives a complete classification, and in particular disproves the conjecture. The classification is formalised in Lean 4.
\end{abstract}
\maketitle
\section{Introduction}
For a set $X$, let $\mathrm{Top}(X)$ be the lattice of all topologies on $X$, ordered by inclusion. An interval $[\sigma,\tau]$ consists of \emph{all} topologies $\mu$ with $\sigma\subseteq\mu\subseteq\tau$. We require the lower topology $\sigma$ to be Hausdorff; every topology above it is then Hausdorff as well.

The question of which finite lattices occur as such intervals has been studied in connection with separation axioms and the size of the underlying set. For $T_1$ intervals, the distributivity necessity is due to Rosick\'y \cite{Ros} and the sufficiency to Valent and Larson \cite{VL}. Knight, Gartside and McIntyre \cite{KGM} proved the Hausdorff classification on sets of unrestricted cardinality in ZFC, and asked about countable realisations. Good, McIntyre and Watson \cite{GMW} studied finite intervals between regular and Hausdorff topologies. In the concluding paragraph of the author manuscript, they ask for the classification for Hausdorff topologies on a countable set and conjecture the nonrealisability of $\mathcal O(\Lambda)$, where $\Lambda$ is the poset $\{a,b,c\}$ with $a<c$ and $b<c$, and $\mathcal O(P)$ denotes the lattice of downsets of $P$.

The countability condition can be imposed without losing any finite distributive lattice. The topologies in our construction depend on a single free ultrafilter on $\mathbb N$ and its finite iterates. The main idea is to make a refinement at a single distinguished point encode the downsets of a prescribed finite poset, while retaining enough separation away from that point to keep the topology Hausdorff.

\begin{theorem}\label{theorem}
A finite lattice is isomorphic to a full interval between two Hausdorff topologies on a countably infinite set if and only if it is nonempty and distributive.
\end{theorem}
In particular, $\mathcal O(\Lambda)$ occurs, contrary to the conjecture of Good, McIntyre and Watson. No regularity assertion is made: the result concerns Hausdorff intervals, not the separate classification for regular endpoints.

\section{The construction}
By the representation theorem for finite distributive lattices, it suffices for realisation to construct an interval isomorphic to $\mathcal O(P)$ for each finite poset $P$. The empty poset gives a singleton lattice, realised by taking the same discrete topology for both endpoints on $\mathbb N$. Henceforth assume $P$ is nonempty.

Choose distinct positive integers $d(a)$, $a\in P$, with $d(a)<d(b)$ whenever $a<b$ (use a linear extension of $P$). Let
\[
 S_a=\{a\}\times\mathbb N^{d(a)},\qquad X=\{p\}\sqcup\bigsqcup_{a\in P}S_a.
\]
This set is countably infinite. Fix a free ultrafilter $\mathcal U$ on $\mathbb N$. For $k\ge1$ write $\mathcal U^k$ for its iterated product: for positive $r,s$, a set $W\subseteq\mathbb N^{r+s}$ belongs to $\mathcal U^{r+s}$ if and only if
\[
 \{u\in\mathbb N^r: W_u\in\mathcal U^s\}\in\mathcal U^r,
 \qquad W_u=\{v\in\mathbb N^s:(u,v)\in W\}.
\]
These ultrafilters are defined by iterating the original ultrafilter quantifier. The displayed identity follows by grouping its quantifiers; it is the only product property needed below. A set fixing any one tuple coordinate to a prescribed value is not large, since $\mathcal U$ is free.

Given $O\subseteq X$, write $O_a=\{s:(a,s)\in O\}$. Define $O$ to be $\sigma$-open by the following two conditions:
\begin{enumerate}
\item If $p\in O$, then $O_a\in\mathcal U^{d(a)}$ for all $a\in P$.
\item If $(a,s)\in O$ and $a<b$, then
\[
 \{t\in\mathbb N^{d(b)-d(a)}:(b,st)\in O\}\in\mathcal U^{d(b)-d(a)},
\]
where $st$ denotes concatenation.
\end{enumerate}
The ultrafilter axioms give closure under arbitrary unions and finite intersections, and $\varnothing,X$ satisfy the conditions. Thus $\sigma$ is a topology.

\begin{lemma}\label{hausdorff}
The topology $\sigma$ is Hausdorff.
\end{lemma}
\begin{proof}
For a nonempty finite tuple $s$, let $C_s$ consist of those $(a,t)$ whose tuples begin with $s$. The sets $C_s$ are open: any descendant of a point with that prefix has it as well. Their complements are open. At $p$, the excluded tuple sets in every stratum are either empty or prescribe a coordinate, and hence their complements are large. At any other point outside $C_s$, descendants either cannot acquire the prefix $s$, or can acquire it only by fixing a coordinate in the suffix; in either case the allowed suffixes form a large set. Thus $C_s$ is clopen.

Every point except $p$ lies in some $C_s$. Distinct tuples are separated by a prefix cylinder: if one is a prefix of the other, take the longer tuple. Two distinct labels cannot have the same tuple because the depths are distinct. Therefore any two distinct points of $X$ are separated by a clopen set and its complement, proving the assertion.
\end{proof}

We shall need the exact range of the neighbourhood traces at $p$.
\begin{lemma}\label{trace}
Given $b\in P$ and $W\in\mathcal U^{d(b)}$, there exists a $\sigma$-open neighbourhood $V$ of $p$ with $V_b=W$.
\end{lemma}
\begin{proof}
Define $V_b=W$. For each $a<b$ let
\[
 V_a=\{s:W_s\in\mathcal U^{d(b)-d(a)}\}.
\]
For $a\not\le b$ take $V_a=\mathbb N^{d(a)}$. Include $p$ in $V$. The product identity gives the first openness condition. If $a<c\le b$ and $s\in V_a$, apply the same identity to $W_s$ to obtain the required large suffix fibre in $V_c$ (for $c=b$ this is immediate). If $c\not\le b$ the fibre is full. These exhaust all possible comparisons $a<c$ and prove the second condition.
\end{proof}

\section{The entire interval}
Let $\tau=\sigma\vee\{\{p\}\}$, that is, the topology generated by $\sigma$ together with the singleton $\{p\}$. For any downset $D\subseteq P$, set
\[
 U_D=\{p\}\cup\bigcup_{a\notin D}S_a,
 \qquad \nu_D=\sigma\vee\{U_D\}.
\]
The set $U_D\setminus\{p\}$ is $\sigma$-open by the second condition, since $P\setminus D$ is upward closed. Hence $U_D$ is $\tau$-open and $\nu_D\in[\sigma,\tau]$.

\begin{lemma}\label{exact}
The map $D\mapsto\nu_D$ is an order isomorphism of $\mathcal O(P)$ onto $[\sigma,\tau]$.
\end{lemma}
\begin{proof}
Any intermediate topology agrees locally with $\sigma$ away from $p$. More precisely, for every $\tau$-open $O$, the set $O\setminus\{p\}$ is $\sigma$-open, since $\sigma$ is $T_1$ and the only added generator is $\{p\}$. Given $\mu\in[\sigma,\tau]$, define
\[
 D(\mu)=\{a\in P:\text{some }\mu\text{-open neighbourhood of }p\text{ misses }S_a\}.
\]
The second openness condition away from $p$ implies that if a neighbourhood misses $S_a$, it also misses every $S_b$ with $b\le a$. Indeed a point of $S_b$ in that neighbourhood, with $b<a$, would force a large and hence nonempty suffix fibre in $S_a$. Thus $D=D(\mu)$ is a downset. By finiteness, intersect witnessing neighbourhoods at $p$ to obtain one which misses every stratum in $D$. Together with the $\sigma$-open set $U_D\setminus\{p\}$ its union is $U_D$, which is therefore $\mu$-open. This proves $\nu_D\subseteq\mu$.

For the converse, let $O$ be $\mu$-open with $p\in O$. If $a\notin D$, the trace $O_a$ is $\mathcal U^{d(a)}$-large. Otherwise its complement is large by the ultrafilter property. Lemma~\ref{trace} supplies a $\sigma$-neighbourhood at $p$ with that complement as trace in $S_a$; intersecting it with $O$ would put $a$ in $D$. For each $a\notin D$, use Lemma~\ref{trace} again, this time with trace $O_a$, and intersect the resulting finitely many $\sigma$-neighbourhoods to obtain $V$. Then $p\in V\cap U_D\subseteq O$. Since $O\setminus\{p\}$ is $\sigma$-open, $O$ is $\nu_D$-open. All opens not containing $p$ are already $\sigma$-open, proving $\mu=\nu_D$.

By the definition of $U_D$, every $a\in D$ belongs to $D(\nu_D)$. For $a\notin D$, every $\nu_D$-neighbourhood at $p$ contains the intersection of $U_D$ with a $\sigma$-neighbourhood at $p$, whose trace on $S_a$ is large and nonempty. Thus $D(\nu_D)=D$. This also gives injectivity and reflects order. If $D\subseteq D'$, then $U_D=U_{D'}\cup (U_D\setminus\{p\})$ is $\nu_{D'}$-open, so $\nu_D\subseteq\nu_{D'}$. The isomorphism follows.
\end{proof}

For $P=\Lambda$, the downsets are precisely
\[
 \varnothing,\quad\{a\},\quad\{b\},\quad\{a,b\},\quad\{a,b,c\}.
\]
Thus the construction with $d(a)=1,d(b)=2,d(c)=3$ gives the specified five-element interval, even though the source's regular-topology obstruction does not permit this lattice with countable regular endpoints.

\section{Necessity of distributivity}
For completeness we include a direct argument for the necessity (the $T_1$ version is due to Rosick\'y \cite{Ros}). Let $[A,B]$ be finite with $A$ Hausdorff. Write $N_T(x)$ for the family of neighbourhoods of $x$ in topology $T$. A point $x$ is called changing if $N_B(x)\ne N_A(x)$. For each changing point $x$ define the intermediate topology
\[
 T_x=\{O\in B: x\notin O\text{ or }O\in N_A(x)\}.
\]
This is a topology by the neighbourhood axioms. Distinct changing points yield distinct topologies: given $x\ne y$ and a $B$-open set $O$ containing $x$ which is not an $A$-neighbourhood at $x$, $O\setminus\{y\}$ is $B$-open by the $T_1$ property, is in $T_y$, and is not in $T_x$. Since the interval is finite, the set of changing points is finite.

For any two intermediate topologies $T,V$ we now show
\[
 N_{T\cap V}(x)=N_T(x)\cap N_V(x).
\]
Only the inclusion from right to left requires proof. If $O$ is a neighbourhood of $x$ in both topologies, choose opens $U\in T$ and $Q\in V$ with $x\in U\cap Q$ and $U,Q\subseteq O$. Choose $L\in A$ containing $x$ and missing every other changing point (delete the finitely many other points). The set $C=L\cap(U\cup Q)$ is $B$-open, contains $x$ and is contained in $O$. It is a neighbourhood of $x$ in both $T$ and $V$. At every other point of $C$, it is an $A$-neighbourhood since that point is not changing. Consequently $C$ is open in both $T$ and $V$ by the local characterisation of openness.

Given three intermediate topologies $S,T,V$, we prove
\[
 S\cap(T\vee V)=(S\cap T)\vee(S\cap V).
\]
The right side is contained in the left side by monotonicity. Conversely let $O$ be open in $S$ and $T\vee V$, and let $x\in O$. There are $U\in T$, $Q\in V$ with $x\in U\cap Q\subseteq O$. Then $O\cup U$ is a neighbourhood of $x$ in $S$ and $T$, and $O\cup Q$ is one in $S$ and $V$. By the neighbourhood identity just proved, their intersection is a neighbourhood in $(S\cap T)\vee(S\cap V)$ contained in $O$. Since this works at every point of $O$, the displayed equality follows. Thus the interval is a nonempty distributive lattice.

Together with Lemma~\ref{exact} and finite distributive lattice representation this completes the proof of Theorem~\ref{theorem}.

\section{Formal verification}
The accompanying Lean 4 development constructs a free ultrafilter using classical choice, establishes the requisite finite product identities, and proves the full classification, including the finite distributive lattice representation and the necessity argument above. The formal construction uses lists of natural numbers with the prescribed depths and treats wrong-length lists as extra isolated points. These do not alter the interval; this convention allows a uniform countable presentation. The checked endpoints are \texttt{GMW.allDownsets}, \texttt{GMW.lambdaCounterexample} and \texttt{GMW.characterization}. The first realises every inhabited finite poset's downset lattice, the second identifies the five downsets of $\Lambda$, and the third gives the exact classification on a countably infinite set. The singleton case is handled separately.

The two modules were independently rebuilt in a fresh directory with the same verified Lean 4.19.0 runtime, without Mathlib. The kernel replay checked 287 safe declarations (231 in the construction and 56 in the classification); 27 named compiler auxiliaries are excluded from the separate replay, and 65 theorem audits use only the standard axioms. Hashes and exact logs accompany the source.
\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying archive contains the Lean source, reproduction instructions and verification logs, available with this manuscript at \href{https://doi.org/10.5281/zenodo.25830219}{\nolinkurl{10.5281/zenodo.25830219}}.
\backmattersection{Use of AI tools}
\aidisclosure

\end{document}